\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Source mutual information near the ideal real-quantum simulation threshold},pdfauthor={Lin Tao}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\id}{\mathbb I}
\newcommand{\norm}[1]{\left\|#1\right\|}

\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\eps}{\varepsilon}
\newcommand{\Pbar}{\overline P}
\newcommand{\calL}{\mathcal L}
\newcommand{\calR}{\mathcal R}
\allowdisplaybreaks[1]
\title{Source mutual information near the ideal\\real-quantum simulation threshold}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\ \href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\\ \href{https://orcid.org/0009-0004-1291-515X}{ORCID: 0009-0004-1291-515X}}
\date{27 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We quantify the loss of accuracy forced by a deficit in the quantum mutual information of the actual sources in a real-Hilbert-space simulation of the ideal Renou entanglement-swapping record. The target consists of all 288 joint probability entries. For arbitrary finite-dimensional real strategies with source mutual information at most $\ln 2-\kappa$ nats, the minimax entrywise error is of order $\kappa/\ln(1/\kappa)$ as $\kappa\downarrow0$. We prove explicit dimension-independent two-sided bounds. The converse converts the Bell deficit into a linear loss of an unconditional skew-orientation correlation, extracts a two-rebit state by fixed real source-local channels, and uses its exact entropy. A mixture of aligned and misaligned distributed real flags attains the matching order, with exact error $h^{-1}(\kappa)/(8\sqrt2)$ for binary entropy $h$. We recover the known exact-extraction mechanism at the endpoint $\ln2$ and give an elementary comparison with half trace distance to the product of the actual marginals. The asymptotic leading coefficient of the optimal error is not determined.
\end{abstract}

\section{Introduction}
Entanglement swapping supplies a finite network test in which the distinction between real and complex quantum theory is sensitive to the independence of the sources. Renou et al.~\cite{renou} give an ideal complex record and a Bell-functional obstruction to a real strategy with independent sources. Weilenmann, Gisin and Sekatski~\cite{wgs} relax source independence, quantify it geometrically, and identify the correlated two-rebit resource extractable at the ideal Bell score. Their exact extraction and sufficient shared-rebit construction already explain the exact simulation mechanism. These results motivate a different quantitative question: how does the best attainable complete-record error behave just below the necessary quantum mutual information of the sources?

We use mutual information of the actual premeasurement density across the two physical source systems, not a classical latent variable or a postselected conditional state. Arbitrary finite real dimensions, correlated source densities and local real POVMs are allowed. Our main result is a nonlinear deficit law for the complete fixed ideal record. The key is that a Bell deficit bounds the loss of a fixed unconditional orientation \emph{linearly}, even though the individual state-dependent reflection errors are of square-root order. A real local channel converts this orientation into a two-rebit output whose entropy can be evaluated without a dimension-dependent continuity estimate. An explicit physical flag mixture gives the matching order.

The exact endpoint and shared-rebit mechanism are known. Geometric source-distance measures have also been studied in Ref.~\cite{wgs}. We distinguish these from the mutual-information deficit law; we do not claim an exhaustive priority comparison. Our model is a single fixed probability record, not an unrestricted network composition or an experimental or finite-sample theorem.

\section{Record and resource}
\label{sec:record}
The source systems are $\calL=AB_1$ and $\calR=B_2C$. Alice chooses $x\in\{1,2,3\}$, Charlie chooses $z\in\{1,\ldots,6\}$, and their outcomes are $a,c\in\{-1,+1\}$. Bob has one measurement with four outcomes $b=b_1b_2\in\{00,01,10,11\}$. Each of the 18 setting pairs has all 16 joint outcomes retained.

In the reference complex realization of Ref.~\cite[preprint, Appendix E, Eqs.~(E2)--(E3)]{renou}, two independent sources each distribute the state $\Phi^+=\ket{\phi^+}\bra{\phi^+}$, with
\[
\ket{\phi^\pm}=(\ket{00}\pm\ket{11})/\sqrt2,\qquad
\ket{\psi^\pm}=(\ket{10}\pm\ket{01})/\sqrt2.
\]
Bob measures the Bell projectors in the order $\phi^+,\psi^+,\phi^-,\psi^-$. Define the Pauli matrices, numbered in the order used here, by
\[
\sigma_1=Z=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\quad
\sigma_2=X=\begin{pmatrix}0&1\\1&0\end{pmatrix},\quad
\sigma_3=Y=\begin{pmatrix}0&-i\\i&0\end{pmatrix}.
\]
Alice's ideal observables are $\overline A_x=\sigma_x$. Charlie's are $\overline C_z=\sum_{j=1}^3 n_{zj}\sigma_j$, with
\[
(n_{zj})=\frac{1}{\sqrt2}
\begin{pmatrix}
1&1&0\\1&-1&0\\1&0&1\\1&0&-1\\0&1&1\\0&1&-1
\end{pmatrix}.
\]
For each $b$ the Bell correlation signs are
\[
s_1(b)=(-1)^{b_2},\qquad s_2(b)=(-1)^{b_1},\qquad
s_3(b)=-(-1)^{b_1+b_2}.
\]
\begin{table}[ht]
\centering
\begin{tabular}{ccrrr}
\toprule
$b$ & Bell vector & $s_1$ & $s_2$ & $s_3$\\
\midrule
$00$ & $\phi^+$ & $+1$ & $+1$ & $-1$\\
$01$ & $\psi^+$ & $-1$ & $+1$ & $+1$\\
$10$ & $\phi^-$ & $+1$ & $-1$ & $+1$\\
$11$ & $\psi^-$ & $-1$ & $-1$ & $-1$\\
\bottomrule
\end{tabular}
\caption{Diagonal Pauli correlations of the four Bell vectors. Their sign product is always $-1$.}
\label{tab:sign}
\end{table}
Indeed, writing the four-qubit vector as $\tfrac12\sum_{j,k=0}^1\ket{j,j,k,k}$, contraction with Bob's (real) Bell bra yields $\tfrac12\ket{\beta_b}_{AC}$, where $\ket{\beta_b}$ is the corresponding Bell vector. Its squared norm is $1/4$. Each such vector is an eigenvector of $Z\otimes Z$ and $X\otimes X$ with the tabulated signs, and $Y\otimes Y=-(Z\otimes Z)(X\otimes X)$. Cross-axis products have zero mean, since $\sigma_i\otimes\sigma_j$ for $i\ne j$ anticommutes with $\sigma_i\otimes\sigma_i$. Each one-qubit marginal is $\id_2/2$. Expanding the ideal effects $(\id+a\overline A_x)/2$ and $(\id+c\overline C_z)/2$ therefore gives the full target:
\begin{equation}
\boxed{\Pbar(a,b,c\mid x,z)=\frac{1+ac\,s_x(b)n_{zx}}{16}.}
\label{eq:target}
\end{equation}
This formula specifies all $3\cdot6\cdot2\cdot4\cdot2=288$ entries, including those with $n_{zx}=0$. For each setting pair the sum over $a,c$ at fixed $b$ is $1/4$, and the sum over all outcomes is one.

A legally correlated real comparator consists of a real symmetric positive density $\rho$ of trace one on $AB_1B_2C$, and real POVMs $M_{a|x}$, $N_b$, $L_{c|z}$ on $A$, $B_1B_2$, $C$, respectively. The record is
\[
P(a,b,c\mid x,z)=\Tr\rho(M_{a|x}\otimes N_b\otimes L_{c|z}).
\]
State and measurement menus are fixed independently of the chosen inputs. All distributed correlated auxiliaries must be included in $\rho$ on the indicated physical cut. Independently appended local ancillas are permitted. No purity, separability, or uniform dimension bound is imposed, but each individual strategy is finite dimensional. We consider
\begin{align}
I_\rho(\calL:\calR)
 &=D(\rho\Vert\rho_\calL\otimes\rho_\calR)\notag\\
 &=S(\rho_\calL)+S(\rho_\calR)-S(\rho),\label{eq:mi}\\
\delta(P)&=\max_{a,b,c,x,z}|P(a,b,c\mid x,z)-\Pbar(a,b,c\mid x,z)|,\notag\\
\delta_*(\kappa)&=\inf_{I_\rho(\calL:\calR)\le\ln2-\kappa}\delta(P),
\qquad 0\le\kappa\le\ln2.\label{eq:opt}
\end{align}
Here $S(\omega)=-\Tr\omega\ln\omega$ and $D$ is quantum relative entropy, with the usual support convention. All logarithms are natural. These entropies may be evaluated on the complexifications of real densities; this mathematical convention introduces no physical complex measurement. In particular the product in \eqref{eq:mi} consists of the actual state marginals. Equivalently the mutual information minimizes relative entropy to a product, because the relative entropy to any other product exceeds it by the sum of the two marginal relative entropies. This does not identify it with a geometric trace-distance minimization.

\section{Main result}
Let $h(u)=-u\ln u-(1-u)\ln(1-u)$ for $0\le u\le1$, extended continuously at the endpoints. Write $e(\kappa)=h^{-1}(\kappa)$ for the inverse of its restriction to $[0,1/2]$. Define the nonoptimized absolute constants
\begin{align}
a_0&=2(1+\sqrt2), & c_1&=(3a_0+8)/2,\
H_0&=18+c_1(c_1+6), & M_0&=96\sqrt2\,H_0.\label{eq:constants}
\end{align}
\begin{theorem}\label{thm:main}
The minimum source mutual information of an exact real realization of \eqref{eq:target} is $\ln2$ nats, and it is attained. For the full optimization \eqref{eq:opt},
\begin{equation}
\boxed{\frac{e(\kappa)}{M_0}\le\delta_*(\kappa)\le
\frac{e(\kappa)}{8\sqrt2}\quad (0\le\kappa\le\ln2).}
\label{eq:bounds}
\end{equation}
In particular,
\begin{equation}
\delta_*(\kappa)=\Theta\!\left(\frac{\kappa}{\ln(1/\kappa)}\right)
\qquad(\kappa\downarrow0).
\label{eq:asymp}
\end{equation}
The right side of \eqref{eq:bounds} equals the error of an explicit finite-dimensional flag construction; it is not asserted to be the optimal constant.
\end{theorem}
The converse will pass through a two-rebit state $\tau_\gamma=(\id_4+\gamma Y\otimes Y)/4$ extracted by a product of real channels across the original source cut, where $|\gamma|\le1$ and $1-\gamma\le 2M_0\delta(P)$. Crucially no conditioning on a Bob outcome is used in the extraction.

\section{Subnormalized CHSH consistency}
For a legal record define the unnormalized correlators $S_{xz}^{b}=\sum_{a,c}ac\,P(a,b,c\mid x,z)$. Introduce the branch Bell functional
\begin{align}
 B_b={}&s_1(S_{11}^b+S_{12}^b)+s_2(S_{21}^b-S_{22}^b)\notag\\
 &+s_1(S_{13}^b+S_{14}^b)+s_3(S_{33}^b-S_{34}^b)\notag\\
 &+s_2(S_{25}^b+S_{26}^b)+s_3(S_{35}^b-S_{36}^b),
\label{eq:bell}
\end{align}
where $s_j=s_j(b)$. Set $B=\sum_b B_b$ and $D_B=6\sqrt2-B$.
Each of the twelve signed correlator terms at the target equals $1/(4\sqrt2)$, so $B_b(\Pbar)=6\sqrt2/4$ and $B(\Pbar)=6\sqrt2$. The expansion of $B$ has $12\cdot4\cdot4=192$ probability entries of absolute coefficient one. Hence
\begin{equation}
D_B\le192\delta(P).
\label{eq:deficit}
\end{equation}

For a binary real POVM its observable $F$ is a real symmetric contraction. On the direct sum corresponding to a local two-dimensional ancilla the matrix
\[
\widehat F=\begin{pmatrix}F&\sqrt{\id-F^2}\\
\sqrt{\id-F^2}&-F\end{pmatrix}
\]
is a real symmetric orthogonal reflection: its square is identity by functional calculus, and its compression to the pure ancilla state $\ket0$ equals $F$. Use the same local pure ancilla for all settings, with the appropriate reflection for each. Compression reproduces all binary effects and joint probabilities; appending the pure independent ancillas on $A,C$ preserves source mutual information exactly. Thus we work with Alice's real symmetric reflections $A_1,A_2,A_3$, and Charlie's six real symmetric reflections $D_{ij},E_{ij}$ for $i<j$, in the order $(1,2),(1,3),(2,3)$, where $D_{ij}$ corresponds to the sum row and $E_{ij}$ to the difference row. Bob's POVM is unchanged.

For each Bob outcome define the real positive subnormalized density
\begin{equation}
\omega_b=\Tr_{B_1B_2}\big[(\id_A\otimes N_b^{1/2}\otimes\id_C)
 \rho(\id_A\otimes N_b^{1/2}\otimes\id_C)\big],
\label{eq:branch}
\end{equation}
where $\rho$ now includes the local ancillas when needed. Partial-trace cyclicity on Bob-only factors and $\sum_b N_b=\id$ imply
\begin{equation}
p_b=\Tr\omega_b,\qquad \sum_b p_b=1,\qquad
\sum_b\omega_b=\rho_{AC}.
\label{eq:sumbranch}
\end{equation}
Use any real purification $\psi_b$ of $\omega_b$, obtained for example by real spectral factorization, with $\norm{\psi_b}^2=p_b$ (zero if $p_b=0$). It is a bookkeeping vector, not a physical extra correlated auxiliary. Suppress all identity factors and write $\langle F\rangle_b=\langle\psi_b,F\psi_b\rangle$.

For $i<j$ define the raw symmetric combinations
\[
X_{ij}=(D_{ij}+E_{ij})/\sqrt2,\qquad
Y_{ij}=(D_{ij}-E_{ij})/\sqrt2.
\]
Here $Y_{ij}$ is a raw Charlie operator, not the Pauli $Y$. Reflection identities give $X_{ij}^2+Y_{ij}^2=2\id$, $\{X_{ij},Y_{ij}\}=0$, and each norm is at most $\sqrt2$. The pair term in \eqref{eq:bell} equals the branch expectation of
\[
T_{ij}=\sqrt2(s_i A_iX_{ij}+s_j A_jY_{ij}).
\]
The commuting operators on opposite parties give the exact sum of squares
\begin{equation}
(s_i A_i-X_{ij})^2+(s_j A_j-Y_{ij})^2
 =\sqrt2(2\sqrt2\,\id-T_{ij}).
\label{eq:sos}
\end{equation}
Indeed, the sum of the individual squares of $A_i,A_j,X_{ij},Y_{ij}$ is $4\id$, and the cross terms are exactly $-\sqrt2 T_{ij}$. Define
\[
D_b=6\sqrt2\,p_b-B_b,\qquad e_b^2=\sqrt2 D_b.
\]
Taking branch expectations and summing the three pairs in \eqref{eq:sos} expresses $e_b^2$ as the sum of six squared discrepancy norms. In particular $D_b\ge0$, $D_B=\sum_b D_b\ge0$, and each discrepancy norm is at most $e_b$. No division by $p_b$ is necessary.

\begin{lemma}[Transfer and anticommutation]\label{lem:transfer}
The fixed Charlie reflections
\[
C_1=\sgn(X_{12}),\qquad C_2=\sgn(Y_{12}),\qquad
C_3=\sgn(Y_{13}),
\]
with $\sgn(0)=+1$, satisfy for every branch
\begin{align}
\norm{(A_i-s_iC_i)\psi_b}&\le2e_b,\label{eq:transfer}\\
\norm{\{A_i,A_j\}\psi_b}&\le a_0e_b\quad (i\ne j).\label{eq:anticomm}
\end{align}
\end{lemma}
\begin{proof}
For a relevant raw Charlie operator $R$ and commuting reflection $F=s_iA_i$, the simultaneous eigenvalues $(r,f)$ obey $|\sgn(r)-r|\le|f-r|$, since $f=\pm1$ and $\sgn(r)$ is a nearest sign even at zero. Thus $\norm{(\sgn(R)-R)\psi_b}\le\norm{(F-R)\psi_b}\le e_b$; the triangle inequality proves \eqref{eq:transfer}. The reflection choices do not depend on $b$.

For \eqref{eq:anticomm}, use the two raw combinations for the pair $i<j$ and abbreviate them as $X',Y'$. The exact transfer identity is
\[
 A_iA_j-s_is_jY'X'
 =A_i(A_j-s_jY')+s_jY'(A_i-s_iX').
\]
Its action on $\psi_b$ has norm at most $(1+\sqrt2)e_b$ by \eqref{eq:sos} and the raw operator norms. The reversed order has the analogous estimate with $X'Y'$. Add the two identities and use $\{X',Y'\}=0$. This gives \eqref{eq:anticomm} with $a_0$ as in \eqref{eq:constants}; no anticommutation of the regularized $C_i$ has been assumed.
\end{proof}

\section{Linear loss of unconditional orientation}
\label{sec:orientation}
\begin{lemma}[Unconditional orientation]\label{lem:orient}
There are real skew-symmetric contractions $K_A,K_C$ fixed by the local measurement menus and independent of $b$ for which
\begin{equation}
\gamma=-\Tr\rho_{AC}(K_A\otimes K_C),\qquad
|\gamma|\le1,\qquad
\gamma\ge1-\sqrt2 H_0D_B\ge1-2M_0\delta(P).
\label{eq:gamma}
\end{equation}
\end{lemma}
\begin{proof}
Put $U=A_1A_2A_3$ and $V=C_1C_2C_3$, both real orthogonal. For any ordering $(i,j,k)$ of the three indices,
\begin{align*}
&A_iA_jA_k-s_is_js_k C_kC_jC_i\\
&=A_iA_j(A_k-s_kC_k)+s_k C_k A_i(A_j-s_jC_j)
+s_ks_j C_kC_j(A_i-s_iC_i).
\end{align*}
Each prefactor is orthogonal, so the action of the right side on $\psi_b$ has norm at most $6e_b$ by \eqref{eq:transfer}. Because $s_1s_2s_3=-1$ for every $b$, using both the forward and reversed order proves
\begin{equation}
\norm{(U+V^T)\psi_b},\quad\norm{(U^T+V)\psi_b}\le6e_b.
\label{eq:reversal}
\end{equation}
Left multiplication of the first relation by $V$ gives $\norm{(UV+\id)\psi_b}\le6e_b$ using cross-party commutativity.

For $W=U,V$ let $S_W=(W+W^T)/2$ and $K_W=(W-W^T)/2$. Denote these symmetric and skew parts by $S_A,K_A$ and $S_C,K_C$, respectively. They are real contractions by orthogonality and the triangle inequality. The polynomial identity
\begin{equation}
U+U^T=\{A_3,A_2\}A_1-A_2\{A_3,A_1\}+\{A_2,A_1\}A_3
\label{eq:symmetric}
\end{equation}
follows by expanding the products and cancelling the two intermediate words. For either anticommutator followed by $A_k$, replace $A_k\psi_b$ by $s_k C_k\psi_b$ at a cost at most $4e_b$ after multiplication by the anticommutator, whose norm is at most two. The commuting Charlie reflection can then be moved to the left, and \eqref{eq:anticomm} bounds the remaining norm by $a_0e_b$. The middle term is bounded directly by $a_0e_b$, since its left prefix is orthogonal. Halving the resulting bound gives $\norm{S_A\psi_b}\le c_1e_b$. Adding the two bounds in \eqref{eq:reversal} and halving gives $\norm{(S_A+S_C)\psi_b}\le6e_b$. In particular,
\begin{equation}
\norm{S_A\psi_b}\le c_1e_b,\qquad
\norm{S_C\psi_b}\le(c_1+6)e_b.
\label{eq:symnorm}
\end{equation}

The crucial improvement in order comes from the exact norm identity for the orthogonal product $UV$ and the real vector $\psi_b$:
\begin{equation}
p_b+\langle UV\rangle_b
=\tfrac12\norm{(UV+\id)\psi_b}^2\le18e_b^2.
\label{eq:square}
\end{equation}
The mixed terms $S_AK_C$ and $K_AS_C$ in the expansion of $UV$ are skew-symmetric (the opposite-party operators commute), so their expectations on real vectors vanish exactly. Because $S_A$ and $S_C$ are symmetric, Cauchy--Schwarz and \eqref{eq:symnorm} give
\[
|\langle S_AS_C\rangle_b|\le c_1(c_1+6)e_b^2.
\]
Combining with \eqref{eq:square} yields
\begin{equation}
-\langle K_AK_C\rangle_b
=-\langle UV\rangle_b+\langle S_AS_C\rangle_b
\ge p_b-H_0e_b^2.
\label{eq:branchorient}
\end{equation}
Both skew matrices are independent of $b$. Summing all four inequalities, using \eqref{eq:sumbranch} and $\sum_b e_b^2=\sqrt2 D_B$, gives the first lower bound in \eqref{eq:gamma}. The second follows from \eqref{eq:deficit} and \eqref{eq:constants}; $|\gamma|\le1$ follows from contractivity of the two skew matrices as operators. In particular the squared loss survives summation over the actual unconditioned state. No estimate on a transformed branch vector or normalized rare branch was used.
\end{proof}

\section{Real source-local extraction and entropy}
\label{sec:entropy}
\begin{lemma}[Real extraction]\label{lem:channel}
Given $K_A,K_C$ as in Lemma~\ref{lem:orient}, a fixed product of genuine real CPTP maps on the original sources sends $\rho$ to
\begin{equation}
\tau_\gamma=\frac{\id_4+\gamma Y\otimes Y}{4}.
\label{eq:tau}
\end{equation}
Each output marginal is $\id_2/2$, and
\begin{equation}
I_\rho(\calL:\calR)\ge \ln2-h((1-\gamma)/2).
\label{eq:entbound}
\end{equation}
\end{lemma}
\begin{proof}
For a real skew-symmetric contraction $K$ on a finite input space, $iK$ is a Hermitian contraction on its complexification. Let
\[
E_r=(\id+r iK)/2,\qquad \Pi_r=(\id_2+rY)/2,\qquad r\in\{-1,1\}.
\]
The $E_r$ form a positive Hermitian POVM, and the $\Pi_r$ are positive rank-one density matrices. As a complex-linear map on the complexified operator space consider
\begin{equation}
\Lambda_K(T)=\sum_{r=\pm1}\Tr(E_rT)\Pi_r.
\label{eq:map}
\end{equation}
This is a CPTP map, but its displayed measure-and-prepare formula uses complex matrices. To verify it is a \emph{real} physical map, use the unnormalized input-first Choi convention:
\begin{align}
J_K&=\sum_{ij}\ket i\bra j\otimes\Lambda_K(\ket i\bra j)\notag\\
&=\sum_{r=\pm1} E_r^T\otimes\Pi_r
=\tfrac12(\id\otimes\id_2-iK\otimes Y).
\label{eq:choi}
\end{align}
In this convention $E_r^T=E_{-r}$, which gives the minus sign in \eqref{eq:choi}. Each summand is positive and $\Tr_{\rm out}J_K=\id_{\rm in}$. Entrywise conjugation swaps the two summands (equivalently, both $iK$ and $Y$ are purely imaginary), so the Choi matrix is real symmetric positive. Real spectral factorization gives $J_K=\sum_\ell v_\ell v_\ell^T$ with real $v_\ell$. Under the reshaping $v_\ell=\sum_i\ket i\otimes R_\ell\ket i$, comparison of the Choi blocks proves
\[
\Lambda_K(T)=\sum_\ell R_\ell T R_\ell^T,\qquad
\sum_\ell R_\ell^TR_\ell=\id.
\]
The latter equality also follows from the partial-trace condition. Thus real Kraus operators, or a real isometry and a local discard, implement the channel. No physical complex $E_r$ or $Y$ measurement is required.

On the complexification $\Lambda_K^*(\id_2)=\id$ and $\Lambda_K^*(Y)=\sum_r r E_r=iK$. Its output lies in $\operatorname{span}\{\id_2,Y\}$. For a real symmetric marginal, the expectation of a real skew $K$ vanishes by transposition. Thus the two local output $Y$ means are zero, while their joint $Y\otimes Y$ expectation is
\[
\Tr\rho_{AC}(iK_A\otimes iK_C)=-\Tr\rho_{AC}(K_A\otimes K_C)=\gamma.
\]
This determines \eqref{eq:tau}, including its two marginals. Its spectrum is $(1+\gamma)/4$ twice and $(1-\gamma)/4$ twice, since $Y\otimes Y$ squares to identity and has zero trace. At $\gamma=1$ the supported Bell subspace consists of $\phi^-$ and $\psi^+$, so $\tau_1=(\Phi^-+\Psi^+)/2$.

On the original $\calL:\calR$ cut define each local channel by appending the local pure ancilla used in the reflection dilation, if needed, discarding that source's Bob half, and applying $\Lambda_{K_A}$ on $A$ or $\Lambda_{K_C}$ on $C$. These channels do not use Bob's joint measurement or any actual Bob outcome. Applied to the product of the original marginals they output the product of the extracted marginals, $\id_4/4$. The quantum relative entropy data-processing inequality for CPTP maps on complex matrices therefore applies to the complexifications of these real channels. Using the exact output spectrum,
\[
I_\rho(\calL:\calR)\ge D(\tau_\gamma\Vert\id_4/4)
=2\ln2-[\ln2+h((1-\gamma)/2)].
\]
This is \eqref{eq:entbound}; the estimate requires no entropy continuity theorem on the arbitrary-dimensional input.
\end{proof}

\paragraph{Converse in Theorem~\ref{thm:main}.}
Let $u=(1-\gamma)/2\in[0,1]$. Under the cap $I_\rho\le\ln2-\kappa$, \eqref{eq:entbound} implies $h(u)\ge\kappa$, hence $u\in[e(\kappa),1-e(\kappa)]$ by symmetry and monotonicity on $[0,1/2]$. No sign assumption on $\gamma$ is necessary. By \eqref{eq:gamma},
\[
e(\kappa)\le u\le M_0\delta(P).
\]
Taking the infimum gives the first inequality in \eqref{eq:bounds}. For zero error, $\gamma=1$ and \eqref{eq:entbound} enforces $I_\rho\ge\ln2$. This is a real source-local extraction of the known exact correlated-rebit resource, together with an entropy evaluation.

\section{Physical flags and the matching upper bound}
\label{sec:flags}
Take two real Bell pairs in the product state $\Phi^+_{AB_1}\otimes\Phi^+_{B_2C}$. Append four rebits, ordered $A',B_1',B_2',C'$, with actual flag density
\begin{align}
\Omega_\eps={}&\frac{1-\eps}{2}\sum_{r=\pm1}
 \Pi_r^{A'}\otimes\Pi_r^{B_1'}\otimes\Pi_r^{B_2'}\otimes\Pi_r^{C'}\notag\\
 &+\frac{\eps}{2}\sum_{r=\pm1}
 \Pi_r^{A'}\otimes\Pi_r^{B_1'}\otimes\Pi_{-r}^{B_2'}\otimes\Pi_{-r}^{C'},
 \qquad 0\le\eps\le1/2.
\label{eq:flags}
\end{align}
Here and below the physical systems are regrouped by party so that the actual source cut is $(AA'B_1B_1'):(B_2B_2'CC')$. The two displayed sums correspond to aligned and opposite orientations. Each pairs complex conjugates with equal weights, so the mixture is a real symmetric positive normalized density. Its individual complex-projector terms are not asserted to be separately preparable real states. All correlated auxiliaries are included in this density, and the two original Bell factors are entirely contained in their own sources.

The two flag-side marginal densities both equal
\[
\omega=\tfrac12(\Pi_+\otimes\Pi_++\Pi_-\otimes\Pi_-).
\]
The four distinct flag projectors in \eqref{eq:flags} are orthogonal on the complexification ($\Pi_+\Pi_-=0$). Consequently the full four-flag spectrum contains $(1-\eps)/2$ twice, $\eps/2$ twice and twelve further zeros, allowing zero weights at endpoints. Each marginal has nonzero spectrum $(1/2,1/2)$. The original physical Bell densities are pure factors on their respective cut sides. The actual source mutual information is therefore exactly
\begin{equation}
I=2\ln2-[\ln2+h(\eps)]=\ln2-h(\eps).
\label{eq:flagmi}
\end{equation}
This is calculated from the physical mixed density and its actual marginals, not from an assumed external classical seed.

Let $M^{\rm id}_{a|x}$ and $L^{\rm id}_{c|z}$ be the ideal effects from Section~\ref{sec:record}. On $AA'$ and $CC'$ implement the respective effects
\begin{align}
M_{a|x}&=M^{\rm id}_{a|x}\otimes\Pi_+
        +\overline{M^{\rm id}_{a|x}}\otimes\Pi_-,\
L_{c|z}&=L^{\rm id}_{c|z}\otimes\Pi_+
        +\overline{L^{\rm id}_{c|z}}\otimes\Pi_-,
\label{eq:flageffects}
\end{align}
where the overline denotes entrywise complex conjugation. Each displayed effect is real because conjugation exchanges its two terms, and positive by block positivity. Summing over its binary outcome gives identity. For these ideal projective effects the construction is also projective. Bob uses the real Bell measurement on $B_1B_2$, tensored with the identity on $B_1'B_2'$, retaining every outcome.

For each of the four formal sign pairs $l,r\in\{\pm1\}$ on the two sources in \eqref{eq:flags}, block orthogonality gives the ideal outer measurements or their complex conjugates according to $l,r$. This is only a computational decomposition of a real density. The reference Bell sources, Bob projectors, and swapped Bell vectors are real. Conjugating either Pauli axis leaves $Z,X$ unchanged and flips $Y$. Since all cross-axis correlators vanish and both local marginals are maximally mixed, the sign-pair record is
\begin{equation}
P_{l,r}(a,b,c\mid x,z)=\frac{1+ac\,s_x(b)n_{zx}t_x(l,r)}{16},
\quad t_1=t_2=1,\quad t_3=lr.
\label{eq:signrecords}
\end{equation}
In particular $P_{+,+}=P_{-,-}=\Pbar$ and $P_{+,-}=P_{-,+}=P_{\rm mis}$. All 288 entries are retained for each sign pair, and each setting pair is normalized, with $p_b=1/4$.
Linearity of the Born rule gives
\begin{equation}
P_\eps=(1-\eps)\Pbar+\eps P_{\rm mis}.
\label{eq:mixture}
\end{equation}
Exactly those entries with $x=3$ and $z\in\{3,4,5,6\}$ differ between the ideal and misaligned records. There are $1\cdot4\cdot4\cdot2\cdot2=64$ such entries; each difference has absolute value $2/(16\sqrt2)$. For $\eps>0$ these are precisely the changed entries of $P_\eps$; at zero all entries agree. Thus the exact error of this construction is
\begin{equation}
\boxed{\delta(P_\eps)=\frac{\eps}{8\sqrt2}.}
\label{eq:flagerr}
\end{equation}
Choosing $\eps=e(\kappa)$ meets the MI cap with equality by \eqref{eq:flagmi}, with error \eqref{eq:flagerr}. In particular $\eps=0$ attains exact simulation at mutual information $\ln2$. Together with the converse, this proves the endpoint and both finite bounds in Theorem~\ref{thm:main}.

\paragraph{Asymptotic inversion.}
As $u\downarrow0$,
$h(u)=u\ln(1/u)+u+O(u^2)$.
With $u=e(\kappa)$, as $\kappa\downarrow0$ we have
\[
\ln(1/\kappa)=\ln(1/u)-\ln(\ln(1/u)+1+O(u)).
\]
The second term is lower order than the first. Hence $u\sim\kappa/\ln(1/\kappa)$, and \eqref{eq:bounds} proves \eqref{eq:asymp}. Neither an interchange of an arbitrary-dimensional limit nor an infimum-attaining strategy is needed for the converse.

\section{Comparison with own-marginal trace distance}
\label{sec:trace}
For comparison define the half trace distance from the product of the actual marginals by
\[
d_{\rm marg}(\rho)=\tfrac12\norm{\rho-\rho_\calL\otimes\rho_\calR}_1,
\]
where $\norm{H}_1=\Tr\sqrt{H^\dagger H}$. This is not a minimization over product densities or separable densities.
\begin{corollary}[Linear deficiency benchmark]
\label{cor:trace}
Every legal strategy satisfies
\[
d_{\rm marg}(\rho)\ge |\gamma|/2\ge\gamma/2\ge1/2-M_0\delta(P).
\]
For $0\le t\le1/2$, let $\delta_{\rm marg}(t)$ be the infimum of the complete-record error over strategies with $d_{\rm marg}\le1/2-t$. Then
\[
\frac{t}{M_0}\le\delta_{\rm marg}(t)\le\frac{t}{8\sqrt2}.
\]
In particular the trace-distance deficiency has linear order near its exact threshold.
\end{corollary}
\begin{proof}
The product real channel of Lemma~\ref{lem:channel} sends $\rho$ and the product of its actual marginals to $\tau_\gamma$ and $\id_4/4$, respectively. Trace-distance contractivity and $Y\otimes Y$ having four singular values one imply
\[
d_{\rm marg}(\rho)\ge \tfrac12\norm{\gamma Y\otimes Y/4}_1
=|\gamma|/2.
\]
Lemma~\ref{lem:orient} supplies the remaining lower bound. For the flag state, label the four orthogonal flag blocks by $l,r\in\{\pm1\}$. Their joint weights are $(1-\eps)/2$ for each equal-sign pair and $\eps/2$ for each opposite-sign pair, with each marginal uniform. The product of the actual flag-side marginals places weight $1/4$ on each of these same blocks. The pure Bell factors cancel in the norm, and all other blocks have zero weight in both densities. The difference therefore has two eigenvalues $(1-2\eps)/4$ and two $-(1-2\eps)/4$ plus zeros. Thus for the physical source state,
\[
d_{\rm marg}(\rho_\eps)=\tfrac12\left(4\frac{1-2\eps}{4}\right)
=\tfrac12-\eps.
\]
Equivalently, the flag orientation correlation of the two sides is $1-2\eps$ and this own-marginal distance is half of it. Taking $\eps=t$ in the same full-record construction proves the upper bound by \eqref{eq:flagerr}. At $t=0$ the exact threshold $1/2$ is realized.
\end{proof}
This elementary comparison is a benchmark rather than a novelty claim. The distinction from \eqref{eq:asymp} is precisely the entropy of the rare orientation-misalignment component, which is of order $\eps\ln(1/\eps)$ rather than $\eps$.

\section{Exact check and relation to previous work}
The accompanying exact arithmetic script evaluates the Born trace using the actual four-qubit input vector and the Bell effect on its middle two factors, rather than presupposing the swapped conditional vector. The flag orthogonality reduces the evaluation to the four sign blocks in \eqref{eq:signrecords}. It verifies $4\times288=1152$ symbolic probabilities, including all setting-pair and Bob-branch normalizations, four ideal branch scores, and the 64 changed entries of magnitude $1/(8\sqrt2)$. It also checks the flag orthogonality, spectra, actual marginal products and orientation spectrum used in the two resources. The check is finite symbolic algebra, not a numerical certificate of the arbitrary-dimensional converse; that converse is given above.

The closest comparisons here are Refs.~\cite{renou,wgs}. The target and Bell functional are the Renou construction (preprint Appendix E); its exact and robust real-theory obstructions in Appendices F--G use CHSH consistency. Our subnormalized sum-of-squares analysis explicitly handles arbitrary Bob weights, including zero. In Ref.~\cite{wgs}, Sec.~IV A, Eq.~(5) of the preprint gives the local extraction of $(\Phi^-+\Psi^+)/2$ from the initial sources at the maximal Bell value, and Sec.~V A, Eq.~(8) gives the sufficient shared-rebit mechanism. Thus the exact endpoint MI of $\ln2$ follows from known exact extraction and sufficiency by elementary entropy and data processing. It is not a new exact self-test.

Reference~\cite{wgs} also defines geometric distances to product and real separable states (Sec.~IV, Eq.~(4)), and discusses real entanglement of formation. Its Appendix A evaluates the two geometric distances as $1/2$ for the ideal correlated rebit and the real entanglement of formation as one bit. The nonideal Bell-score tradeoffs of Sec.~IV B concern geometric constraints, not the actual-source MI ceiling used here. Our own-marginal trace-distance corollary is an explicitly derived comparative benchmark, not a substitution for their closest-product measure. Quantum MI depends on the joint density and its marginals, not on choosing a real separable decomposition.

The added quantitative content relative to these two discussions is the linear loss of \emph{unconditional} skew orientation, its dimension-independent real Choi extraction, and the exact output entropy combined with the actual misaligned flag density. Together these establish the nonlinear MI-deficit order rather than a continuity estimate based on square-root loss. The constants are not optimized, and the comparison is limited to the stated primary works, not a comprehensive priority search.

\section{Conclusion}
For the complete ideal 288-entry Renou record the exact simulation threshold in actual source quantum mutual information is $\ln2$ nats. Just below it, a deficit of $\kappa$ nats forces an entrywise error of order $\kappa/\ln(1/\kappa)$, and the explicitly mixed real flags attain that order. Subnormalized branches serve only to prove the unconditional orientation bound; the resource comparison uses genuine trace-preserving real local maps before Bob conditioning. The exact endpoint and geometric threshold mechanisms are known; the nonlinear deficit law is the focus of the present analysis. The result is restricted to this finite record and fixed real strategies in arbitrary finite dimensions; it makes no generalized-composition, additional-measurement, experimental, or leading-constant claim.

\section*{AI disclosure}
This work was developed under the author's direction with extensive assistance from generative AI in mathematical research and manuscript preparation. The AI assistant contributed to the mathematical arguments and drafted most of the manuscript.

\bibliographystyle{unsrt}
\bibliography{references}
\end{document}